\documentclass[12pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{mathtools,amsthm,amssymb}
\usepackage{txfonts}
\usepackage{microtype}
\usepackage[letterpaper,textwidth=160mm,textheight=235mm,centering]{geometry}
\usepackage{indentfirst,needspace,cite}
\usepackage[colorlinks=true,linkcolor=blue,urlcolor=blue,citecolor=blue]{hyperref}

\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}{Lemma}[section]

\newtheorem{claim}{Claim}

\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcounter{casegroup}
\newcounter{case}[casegroup]
\newcounter{subcase}[case]
\renewcommand{\thesubcase}{\thecase.\arabic{subcase}}

\newcommand{\resetcases}{\stepcounter{casegroup}}
\newenvironment{case}[2][1.5mm]{%
  \vspace{#1}%
  \noindent\refstepcounter{case}\textbf{Case \thecase.} #2%
  \space\vspace{1mm}%
}{}

\makeatletter
\renewcommand{\@maketitle}{%
  \newpage\null\vskip 1em
  \begin{center}
    {\Large\@title\par}%
    \ifx\@author\@empty\else
      \vskip 1em{\normalsize\begin{tabular}[t]{c}\@author\end{tabular}\par}%
    \fi
    \ifx\@date\@empty\else\vskip .75em{\normalsize\@date\par}\fi
  \end{center}\par\vskip 1em}
\makeatother

\hypersetup{
  pdftitle={Regular factors and the k-th binding number of graphs},
  pdfauthor={Ao Fan, Ruifang Liu, Jinlong Shu},
  pdfsubject={Sharp degree bounds for regular factors under a higher-order neighborhood condition}
}

\begin{document}

\title{Regular factors and the $k$-th binding number of
graphs\footnote{Supported by the National Natural Science Foundation of China
{(Nos. 12371361 and 12471331)} and Distinguished Youth Foundation of Henan Province {(No. 242300421045)}.}}
\author{\bf Ao Fan$^{a}$, {\bf Ruifang Liu$^{a}$}\thanks{Corresponding author.
E-mail addresses: rfliu@zzu.edu.cn (R. Liu), fanaozzu@163.com (A. Fan), jlshu@shnu.edu.cn (J. Shu).}, {\bf Jinlong Shu$^{b}$}\\
{\footnotesize $^a$ School of Mathematics and Statistics, Zhengzhou University, Zhengzhou, Henan 450001, China} \\
{\footnotesize $^b$ School of Finance and Business, Shanghai Normal University, Shanghai 200233, China}}
\date{}
\maketitle
{\flushleft\large\bf Abstract}
The binding number of a graph, introduced by Woodall [J. Combin. Theory, Ser. B, 1973], is a central topic in structural and extremal graph theory. Recently, Chen et al.~[Discrete Math., 2026] introduced the $k$-th binding number $\beta^k(G)$. For every integer $k\ge2$, Chen et al. proved that a graph $G$ of order $n$ has a $k$-factor if $\beta^k(G)\ge1$ and $kn$ is even. They also constructed a graph $G$ with $\beta^k(G)\ge1$ and no $2k$-factor, which naturally led them to pose the following problem. For which integers $t$ with $k+1\le t\le2k-1$ does every graph $G$ of order $n$ with $\beta^k(G)\ge1$ and $nt$ even have a $t$-factor? In this paper, we completely resolve this problem by showing that a graph $G$ of order $n$ with $\beta^k(G)\ge1$ and even $nt$ contains a $t$-factor, where $2\le k\le t\le2k-2.$ Furthermore, for every $k\ge2$, we construct a graph $G$ of even order $20k-18$ with $\beta^k(G)=1$ and no $(2k-1)$-factor, which implies that the upper bound $2k-2$ on $t$ is best possible.

\begin{flushleft}
\textbf{Keywords:} $k$-th binding number; regular factors; higher-order neighborhood
\end{flushleft}
\textbf{AMS Classification:} 05C70; 05C35

\section{Introduction}\label{sec:introduction}

All graphs considered in this paper are finite and simple. Let $G$ be a graph with vertex set $V(G)$ and edge set $E(G)$. The order and size of $G$ are denoted by $|V(G)|=n$ and $|E(G)|=e(G)$, respectively. For two vertex-disjoint graphs $G_1$ and $G_2$, the \emph{join} $G_1\vee G_2$ is obtained from $G_1\cup G_2$ by adding all edges between $V(G_1)$ and $V(G_2)$.
For a positive integer $t$, a \emph{$t$-factor} of $G$ is a spanning $t$-regular subgraph. For $v\in V(G)$, let $\Lambda_G(v)$ denote its neighborhood and let $d_G(v)=|\Lambda_G(v)|$. Let $\delta(G)$ denote the minimum degree of $G$. For $S\subseteq V(G)$, let $\Lambda_G(S)=\bigcup_{v\in S}\Lambda_G(v)$. In particular, a vertex of $S$ belongs to $\Lambda_G(S)$ if it has a neighbor in $S$. If $F$ is a $t$-factor of $G$, then counting the incidences of its edges with vertices in $S$ gives $t|S|=\sum_{v\in\Lambda_G(S)}|\Lambda_F(v)\cap S|\le t|\Lambda_G(S)|.$ Thus $|\Lambda_G(S)|\ge|S|$ for every $S\subseteq V(G)$. For a graph of positive order, Woodall~\cite{Woodall1973} defined the \emph{binding number} by
$$
b(G)=\min\left\{\frac{|\Lambda_G(S)|}{|S|}:
  \emptyset\ne S\subseteq V(G),\ \Lambda_G(S)\ne V(G)\right\}.
$$
By definition, $b(G)\ge1$ if and only if $|\Lambda_G(S)|\ge|S|$ for every $S\subseteq V(G)$. The inequality is trivial when $S=\emptyset$ or $\Lambda_G(S)=V(G)$. Thus, if $G$ has a $t$-factor,
then $b(G)\ge1$.

As a fundamental graph invariant, the binding number possesses wide-ranging applications in numerous fields, such as graph theory, network science, quantum sensing, and information processing. A central problem is to understand its relationship with basic structural parameters, including the degree sequence \cite{Bauer2011}, minimum degree \cite{Bauer2012} and connectivity \cite{Woodall1973}. Lower bounds on the binding number $b(G)$ also give sufficient conditions for several structural properties. Woodall \cite{Woodall1973,Woodall1978} established sufficient
conditions for Hamiltonicity, and Shi \cite{Shi1987} obtained a corresponding result for pancyclicity. Katerinis and Woodall \cite{Katerinis1987} studied $k$-factors, and Kano and Tokushige \cite{Kano1992} considered $f$-factors. Chen \cite{Chen1995} and Robertshaw and Woodall
\cite{Robertshaw2002} obtained sufficient conditions for $k$-extendibility, ensuring that every matching of size $k$ extends to a perfect matching. The binding number is also related to clique containment. Shi \cite{Shi1985} gave a sufficient condition for the existence of a triangle, and Lyle and Goddard \cite{Lyle2009} improved upper bounds on the binding number of graphs with no clique of a given order.

Recently, Chen et al.~\cite{Chen2026} introduced the \emph{$k$-th binding number}. For a positive integer $k$ and a vertex subset $S\subseteq V(G)$, let $d_S(v)=|\Lambda_G(v)\cap S|$ for $v\in V(G)$ and $\Lambda_G^k(S)=\{v\in V(G):d_S(v)\ge k\}$. The set $\Lambda_G^k(S)$ is called the \emph{$k$-th neighborhood} of $S$. For $n\ge k$, the $k$-th binding number of $G$ is defined as
\begin{equation*}
\beta^k(G)=\min\left\{\frac{|\Lambda_G^k(S)|}{|S|}:
S\subseteq V(G),\ |S|\ge k,\ \Lambda_G^k(S)\ne V(G)\right\}.
\end{equation*}
Following~\cite{Chen2026}, we put $\beta^k(G)=0$ when $n<k$. For convenience, we write $\Lambda^k(S)$ in place of $\Lambda_G^k(S)$ whenever the graph $G$ is clear from the context.
For $k=1$, we have $\Lambda_G^1(S)=\Lambda_G(S)$, and hence $\beta^1(G)=b(G)$.

Anderson \cite{Anderson1971} proved that every graph $G$ of even order with $\beta^1(G)=b(G)\ge\frac43$ contains a $1$-factor, and that the lower bound $\frac43$ is best possible. For $k=2$, Bar\'at et al. \cite{Barat2024} proved that $\beta^2(G)\ge1$ guarantees a $2$-factor in $G$. The lower bound $1$ is best possible. Chen et al. extended this result to all $k\ge2$.

\begin{thm}[Chen et al.~{\cite{Chen2026}}]\label{thm:chen-factor}
Let $k\ge2$ be an integer and let $G$ be a graph of order $n$. If $\beta^k(G)\ge1$ and $kn$ is even, then $G$ has a $k$-factor.
\end{thm}

The lower bound $1$ on $\beta^k(G)$ is best possible. Moreover, Chen et al. \cite{Chen2026} proved that any graph $G$ with $\beta^k(G)\ge1$ contains at least $k-1$ disjoint perfect or near-perfect matchings. For $n\ge2k+1$, Chen et al.~\cite{Chen2026} constructed a graph $G^*$
by adding a vertex to the complete graph $K_{n-1}$ and joining it to exactly $2k-1$ vertices of the clique. Then $\beta^k(G^*)\ge1$, but $G^*$ has no $2k$-factor since the new vertex has degree $2k-1$. They also proved that $\beta^k(G)\ge1$ implies $\delta(G)\ge2k-1$ for $k\ge2$. Thus, for every $t$ with $k+1\le t\le2k-1$, the necessary condition $\delta(G)\ge t$ is automatically satisfied. In view of Theorem~\ref{thm:chen-factor}, Chen et al.~\cite{Chen2026} asked
the following question. For which integers $t$ with $k+1\le t\le2k-1$ does every graph $G$
with $\beta^k(G)\ge1$ have a $t$-factor whenever $t|V(G)|$ is even? In this paper, we completely resolve this problem.

\begin{thm}\label{thm:classification}
Let $k$ and $t$ be integers with $2\le k\le t\le2k-2$ and let $G$ be a graph of order $n$. If $\beta^k(G)\ge1$ and $nt$ is even, then $G$ has a $t$-factor.
\end{thm}

Theorem~\ref{thm:classification} is sharp in two respects. For each $k\ge2$, the graph $G$ constructed in Section~\ref{sec:sharpness} has order $n=20k-18$ and satisfies $\beta^k(G)=1$.
For $t=2k-1$, we have $nt=2(10k-9)(2k-1)$, so the parity condition is satisfied. However, $G$ has no $(2k-1)$-factor. Hence the upper bound $2k-2$ on $t$ is best possible. The lower bound $1$ on $\beta^k(G)$ is also best possible for every integer $t$ with $k\le t\le2k-2$. For even $n\ge4$, let $G_n=K_{\frac n2-1}\vee(\frac n2+1)K_1$, where $(\frac n2+1)K_1$ denotes the edgeless graph of order $\frac n2+1$. For fixed $k$, Chen et al.~\cite{Chen2026} proved that $\beta^k(G_n)=\frac{n-2}{n+2k}$ for all sufficiently large even $n$. Note that $\beta^k(G_n)$ tends to $1$ from below as $n\to\infty$. However, $b(G_n)\le\frac{n-2}{n+2}<1$. Thus, $G_n$ has no $t$-factor for any $t\ge1$.

\section{Preliminaries}\label{sec:preliminaries}

For $S\subseteq V(G)$, let $G[S]$ denote the subgraph of $G$ induced by $S$ and let $G-S=G[V(G)\setminus S]$. For two disjoint vertex sets $X,Y\subseteq V(G)$, let $e_G(X,Y)$ denote the number of edges with one end in $X$ and the other in $Y$. To state Tutte's factor theorem, we first introduce some notation. Let $t$ be a positive integer and let $S,T$ be two disjoint subsets of $V(G)$. A component $C$ of $G-(S\cup T)$ is said to be \emph{$t$-odd} with respect to $T$ if $t|V(C)|+e_G(V(C),T)$ is odd. Let $q_t(S,T)$ denote the number of such components and define
\begin{equation}\label{eq:tutte}
\eta_t(S,T)=t(|S|-|T|)+\sum_{v\in T}d_{G-S}(v)-q_t(S,T).
\end{equation}

\begin{lem}[Tutte {\cite{Tutte1952}}]\label{lem2.1}
A graph $G$ has a $t$-factor if and only if $\eta_t(S,T)\ge0$ for every pair of disjoint sets $S,T\subseteq V(G)$.
\end{lem}

Let $U=V(G)\setminus(S\cup T)$. Summing $t|V(C)|+e_G(V(C),T)$ over all components $C$ of $G[U]$ gives $t|U|+e_G(U,T)$. By definition, exactly $q_t(S,T)$ of the summands are odd. Thus, $q_t(S,T)\equiv t|U|+e_G(U,T)\pmod 2$. Each edge of $G[T]$ contributes twice to the degree sum over $T$ in $G-S$, whereas each edge joining $T$ and $U$ contributes once. Hence $\sum_{v\in T}d_{G-S}(v)=2e(G[T])+e_G(U,T)$. By~\eqref{eq:tutte}, we obtain
$$
\begin{aligned}
\eta_t(S,T)
\equiv t(|S|-|T|)+e_G(U,T)-\bigl(t|U|+e_G(U,T)\bigr)
&=t(|S|-|T|-|U|)\equiv t(|S|+|T|+|U|)\\&=t|V(G)|\pmod 2.
\end{aligned}
$$
A pair $(S,T)$ of disjoint subsets of $V(G)$ is called a \emph{barrier} for a $t$-factor if $\eta_t(S,T)<0$. If $t|V(G)|$ is even, then $\eta_t(S,T)$ is even by the above congruence. Hence every barrier $(S,T)$ satisfies $\eta_t(S,T)\le-2$ in this case. A \emph{maxmin barrier} is a barrier $(S,T)$ for which $|S|$ is maximum and, subject to this, $|T|$ is minimum. The following lemma bounds $d_T(v)$ for vertices outside $S$.

\begin{lem}[Chen et al.~{\cite{Chen2026}}]\label{lem2.2}
Let $t\ge2$ be an integer such that $t|V(G)|$ is even, and let $(S,T)$ be a maxmin barrier for a $t$-factor in $G$. Then the following hold.\\
(i) $d_T(v)\le t-1$ for every $v\in V(G)\setminus(S\cup T)$.\\
(ii) $d_T(v)\le t-2$ for every $v\in T$.
\end{lem}

To bound $|S|$ from below, we combine the preceding estimates for $d_T(v)$ with a count of common neighbors of pairs of vertices.

\begin{lem}\label{lem2.3}
Let $k\ge2$ be an integer and let $G$ be a graph of order $n\ge k$ with $\beta^k(G)\ge1$. Then the following hold.\\
(i) For $1\le i\le k$, every $i$-element subset of $V(G)$ has at least $2k-i$ common neighbors.\\
(ii) Let $r$ be an integer with $k\le r\le2k-2$ and $nr$ even. If $(S,T)$ is a maxmin barrier for an $r$-factor in $G$, then $|S|\ge k-1$.
\end{lem}
\begin{proof}
\textup{(i)} Let $X\subseteq V(G)$ with $|X|=k$. By definition, $\Lambda^k(X)$ consists of the vertices adjacent to every vertex of $X$. Since $G$ is simple, $d_X(x)\le k-1$ for each $x\in X$.
Thus, $\Lambda^k(X)\cap X=\emptyset$ and hence $\Lambda^k(X)\ne V(G)$. By the definition of $\beta^k(G)$, we have $|\Lambda^k(X)|\ge\beta^k(G)|X|\ge k$. This proves \textup{(i)} for $i=k$.

Let $X\subseteq V(G)$ with $|X|=i$, where $1\le i<k$. Since $n\ge k$, we can extend $X$ to a set $A$ of $k$ vertices. We have $|\Lambda^k(A)|\ge k$, so we may choose $B\subseteq\Lambda^k(A)$
with $|B|=k-i$. Then $B\cap A=\emptyset$ and every vertex of $B$ is adjacent to every vertex of $X$. In particular, $|X\cup B|=i+(k-i)=k$. Applying the same argument to $X\cup B$, we obtain
$|\Lambda^k(X\cup B)|\ge k$ and $\Lambda^k(X\cup B)\cap(X\cup B)=\emptyset$. Thus, each vertex of $\Lambda^k(X\cup B)$ is a common neighbor of $X$ outside $B$. Together, $B$ and $\Lambda^k(X\cup B)$ give at least $(k-i)+k=2k-i$ distinct common neighbors of $X$.

\vspace{1mm}
\textup{(ii)} Let $s^*=|S|$, $t^*=|T|$, $U=V(G)\setminus(S\cup T)$, $q=q_r(S,T)$ and $E=\sum_{v\in T}d_{G-S}(v)$. Since $(S,T)$ is a barrier and $nr$ is even, we have
\begin{equation}\label{eq:barrier-negative}
\eta_r(S,T)=r(s^*-t^*)+E-q\le-2.
\end{equation}
Suppose to the contrary that $s^*\le k-2$ and let $a=2k-2-s^*\ge k$. By \textup{(i)} with $i=2$, any two distinct vertices of $G$ have at least $2k-2$ common neighbors. At most $s^*$ of them lie in $S$, so at least $a$ lie outside $S$. If the two vertices lie in different components of $G[U]$, they have no common neighbor in $U$. Hence they have at least $a$ common neighbors in $T$. If $T=\emptyset$, then $G[U]$ has at most one component. Thus, $q\le1$ and $E=0$, giving $\eta_r(S,T)=rs^*-q\ge-1$, contrary to~\eqref{eq:barrier-negative}. Hence $t^*\ge1$.

By \textup{(i)} with $i=1$, we have $\delta(G)\ge2k-1$. For each $v\in T$, we have $d_{G-S}(v)\ge d_G(v)-s^*\ge a+1$. Thus, $E\ge(a+1)t^*$. Let $P=\{v\in V(G)\setminus S:d_T(v)>0\}$. Then $E=\sum_{v\in P}d_T(v)$, since both sums count each edge of $G[T]$ twice and each edge joining $T$ and $U$ once.

We claim that $q\le|P|$ and $E\ge aq$. If $q\le1$, then $E\ge(a+1)t^*\ge a+1>aq$. Hence $E>0$, so $P\ne\emptyset$ and $|P|\ge1\ge q$. If $q\ge2$, choose one vertex from each $r$-odd component of $G[U]$. Each chosen vertex has at least $a$ common neighbors in $T$ with any other chosen vertex. Hence each of these $q$ vertices belongs to $P$ and contributes at least $a$ to $\sum_{v\in P}d_T(v)$. This proves the claim. We now estimate $E-q$ according to the size of $T$.

\begin{case}{$1\le t^*\le r$.}\label{case:barrier-small}

Since $q\le E/a$ and $a\ge k\ge2$, we have $E-q\ge(1-\frac1a)E\ge(1-\frac1a)(a+1)t^*=(a-\frac1a)t^*$. Substituting $a=2k-2-s^*$, we obtain
$$
\eta_r(S,T)\ge r(s^*-t^*)+\left(a-\frac1a\right)t^*
=s^*(r-t^*)+(2k-2-r)t^*-\frac{t^*}{a}.
$$
By $t^*\le r\le2k-2$, the first two terms on the right are nonnegative. Moreover, $\frac{t^*}{a}\le\frac{2k-2}{k}<2$. Thus, $\eta_r(S,T)>-2$, contrary to~\eqref{eq:barrier-negative}.
\end{case}

\begin{case}{$t^*>r$.}\label{case:barrier-large}

Since $(S,T)$ is a maxmin barrier and $nr$ is even, Lemma~\ref{lem2.2} \textup{(i)} gives $d_T(v)\le r-1$ for $v\in P\cap U$, and Lemma~\ref{lem2.2} \textup{(ii)} gives $d_T(v)\le r-2$ for $v\in P\cap T$. By the definition of $P$, we have $P\subseteq U\cup T$ and $d_T(v)>0$
for every $v\in P$. Thus, $1\le d_T(v)\le r-1$ for every $v\in P$.

We count the ordered triples $(x,y,v)$ with distinct $x,y\in T$ and $v\in P$ adjacent to both $x$ and $y$. Each of the $t^*(t^*-1)$ ordered pairs $(x,y)$ has at least $a$ common neighbors outside $S$, all of which belong to $P$. For each $v\in P$, there are exactly $d_T(v)(d_T(v)-1)$ choices for $(x,y)$. Since $d_T(v)-1\ge0$ and $q\le|P|$, we obtain
$$
\begin{aligned}
at^*\!(t^*\!-1)&\le\sum_{v\in P}d_T(v)(d_T(v)-1)
\le(r-1)\sum_{v\in P}(d_T(v)-1)
=(r-1)(E-|P|)\le(r-1)(E-q).
\end{aligned}
$$
Dividing by $r-1>0$ gives $E-q\ge\frac{at^*(t^*-1)}{r-1}$. Since $t^*(t^*-1)-(2t^*-r)(r-1)=(t^*-r)(t^*-r+1)\ge0$, we have $E-q\ge a(2t^*-r)$. Substituting $s^*=2k-2-a$, we obtain
$$
\eta_r(S,T)\ge r(s^*-t^*)+a(2t^*-r)=r(2k-2-r)+(2a-r)(t^*-r).
$$
Here $2k-2-r\ge0$, $2a-r\ge2k-(2k-2)=2$ and $t^*-r>0$. Thus, $\eta_r(S,T)>0$, contrary to~\eqref{eq:barrier-negative}.
\end{case}

Cases~\ref{case:barrier-small} and~\ref{case:barrier-large} both lead to contradictions. Hence $|S|=s^*\ge k-1$.
\end{proof}

For a graph $H$ and a positive integer $h$, let $ \xi_h(H)=\max_{X\subseteq V(H)}\bigl(|X|-|\Lambda_H^h(X)|\bigr).$
Note that the maximum is taken over all subsets of $V(H)$, including those with fewer than $h$ vertices. In the proof of Theorem~\ref{thm:classification}, we shall estimate $\xi_k(G-S)$ for a maxmin barrier $(S,T)$. For every $X\subseteq V(G-S)$ with $|X|<k$, we have $\Lambda_{G-S}^k(X)=\emptyset$. Thus, by Lemma~\ref{lem2.3} \textup{(ii)}, we obtain
$|X|-|\Lambda_{G-S}^k(X)|=|X|\le k-1\le |S|$. To obtain a lower bound on $\sum_{v\in A}d_H(v)$ in terms of $\xi_k(H)$ for $A\subseteq V(H)$, we shall express this degree sum as the number of edges in a bipartite graph. We first establish the following edge bound.

\begin{lem}\label{lem2.4}
Let $k\ge2$ be an integer and let $B$ be a bipartite graph with parts $X$ and $Y$. For each $P\in\{X,Y\}$, let $p_B(P)=\min_{S\subseteq P}\bigl(|P\setminus S|+|\Lambda_B^k(S)|\bigr)$.
Then $(2k-1)(p_B(X)+p_B(Y))\le2e(B)$.
\end{lem}
\begin{proof}
\edef\savedclaimnumber{\number\value{claim}}
\setcounter{claim}{0}
\def\theHclaim{lem.\thelem.\arabic{claim}}
We proceed by induction on $|V(B)|$. If $V(B)=\emptyset$, then $p_B(X)=p_B(Y)=e(B)=0$. Suppose that $|V(B)|\ge1$ and that the result holds for all bipartite graphs with fewer vertices. Let $W=\{v\in V(B):d_B(v)\ge k\}$. Since $B$ is bipartite, $\Lambda_B^k(X)=W\cap Y$ and $\Lambda_B^k(Y)=W\cap X$. Taking $S=X$ and $S=Y$ in the definitions of $p_B(X)$ and $p_B(Y)$,
respectively, we obtain $p_B(X)\le|W\cap Y|$ and $p_B(Y)\le|W\cap X|$. Thus, $p_B(X)+p_B(Y)\le|W|$. If $W=\emptyset$, the result follows. For each $v\in W$, let $g(v)=d_B(v)-k+1$. These values remain fixed. Let $Q\subseteq W$.

\begin{claim}\label{cl:induced-edge-bound}
If every nonempty $T\subseteq Q$ contains a vertex $v$ with $d_{B[T]}(v)<g(v)$, then $e(B[Q])\le\sum_{v\in Q}(g(v)-1)$.
\end{claim}
\begin{proof}
Starting with $T=Q$, repeatedly delete such a vertex $v$ from $T$ until $T=\emptyset$. Deleting $v$ removes $d_{B[T]}(v)\le g(v)-1$ edges from $B[T]$. Each edge of $B[Q]$ is counted exactly once, when the first of its ends is deleted. Summing over $v\in Q$ proves the claim.
\end{proof}

Suppose first that every nonempty $T\subseteq W$ contains a vertex $v$ with $d_{B[T]}(v)<g(v)$. Taking $Q=W$ in Claim~\ref{cl:induced-edge-bound}, we obtain $e(B[W])\le\sum_{v\in W}(g(v)-1)=\sum_{v\in W}(d_B(v)-k)$. The degree sum over $W$ counts each edge of $B[W]$ twice and each edge leaving $W$ once. Thus, $e(B)\ge\sum_{v\in W}d_B(v)-e(B[W])\ge k|W|$. Hence $(2k-1)(p_B(X)+p_B(Y))\le(2k-1)|W|\le2e(B)$.

Assume that not every nonempty $T\subseteq W$ contains a vertex $v$ with $d_{B[T]}(v)<g(v)$. Then there exists a nonempty set $Z\subseteq W$ such that $d_{B[Z]}(v)\ge g(v)$ for every $v\in Z$. Among all such sets, choose $Z$ of minimum order. Since $g(v)\ge1$ for every $v\in Z$, we have $|Z|\ge2$.

\begin{claim}\label{cl:minimal-set-edges}
$e(B[Z])\le\sum_{v\in Z}g(v)-|Z|+1$.
\end{claim}
\begin{proof}
By the minimality of $Z$, every nonempty $T\subsetneq Z$ contains a vertex $v$ with $d_{B[T]}(v)<g(v)$. Otherwise, $T$ would be a smaller set satisfying the same degree condition. Fix $u\in Z$. Since $|Z|\ge2$, we may take $T=Z\setminus\{u\}$ and choose $z\in T$ with
$d_{B[T]}(z)\le g(z)-1$. Deleting $u$ removes at most one neighbor of $z$. Thus, $g(z)\le d_{B[Z]}(z)\le d_{B[T]}(z)+1\le g(z)$, so $d_{B[Z]}(z)=g(z)$.

Let $Q=Z\setminus\{z\}$. For every nonempty $T\subseteq Q$, we have $T\subsetneq Z$, so $d_{B[T]}(v)<g(v)$ for some $v\in T$. By Claim~\ref{cl:induced-edge-bound}, $e(B[Q])\le\sum_{v\in Q}(g(v)-1)$. Deleting $z$ removes $g(z)$ edges from $B[Z]$. Since $|Q|=|Z|-1$, we obtain
$e(B[Z])=e(B[Q])+g(z)\le\sum_{v\in Q}(g(v)-1)+g(z)=\sum_{v\in Z}g(v)-|Z|+1$.
\end{proof}

Let $B'=B-Z$, $X'=X\setminus Z$ and $Y'=Y\setminus Z$. The sum $\sum_{v\in Z}d_B(v)$ counts each deleted edge once if it joins $Z$ to $V(B')$ and twice if it lies in $B[Z]$. Thus,
$e(B)-e(B')=\sum_{v\in Z}d_B(v)-e(B[Z])$. By Claim~\ref{cl:minimal-set-edges}, we have
$e(B)-e(B')\ge\sum_{v\in Z}(d_B(v)-g(v))+|Z|-1$. Since $d_B(v)-g(v)=k-1$ and $|Z|\ge2$, we obtain
\begin{equation}\label{eq:deleted-edges}
e(B)-e(B')\ge(k-1)|Z|+|Z|-1=k|Z|-1\ge k|Z|-\frac{|Z|}{2}=\frac{(2k-1)|Z|}{2}.
\end{equation}
We next estimate the effect of deleting $Z$ on the two minima.

\begin{claim}\label{cl:bipartite-minima}
$p_B(X)+p_B(Y)\le p_{B'}(X')+p_{B'}(Y')+|Z|$.
\end{claim}
\begin{proof}
Let $S\subseteq V(B')$. Since $S\cap Z=\emptyset$ and $d_{B[Z]}(v)\ge g(v)$ for every $v\in Z$, we have $d_S(v)\le d_B(v)-d_{B[Z]}(v)\le d_B(v)-g(v)=k-1$. Thus, $\Lambda_B^k(S)\cap Z=\emptyset$. Moreover, $B'$ is induced, so $\Lambda_B(v)\cap S=\Lambda_{B'}(v)\cap S$ for every $v\in V(B')$. Hence $\Lambda_B^k(S)=\Lambda_{B'}^k(S)$. Let $S_X\subseteq X'$ and $S_Y\subseteq Y'$ attain the minima $p_{B'}(X')$ and $p_{B'}(Y')$, respectively. By definition,
$$
\begin{aligned}
p_B(X)&\le |X\setminus S_X|+|\Lambda_B^k(S_X)|
=|X\cap Z|+|X'\setminus S_X|+|\Lambda_{B'}^k(S_X)|
=|X\cap Z|+p_{B'}(X'),\\
p_B(Y)&\le |Y\setminus S_Y|+|\Lambda_B^k(S_Y)|
=|Y\cap Z|+|Y'\setminus S_Y|+|\Lambda_{B'}^k(S_Y)|
=|Y\cap Z|+p_{B'}(Y').
\end{aligned}
$$
Adding these inequalities and using $|X\cap Z|+|Y\cap Z|=|Z|$ proves the claim.
\end{proof}

Deleting $Z$ from $B$ leaves a bipartite graph $B'$ with parts $X'$ and $Y'$. Since $Z\ne\emptyset$, we have $|V(B')|<|V(B)|$. Thus, the induction hypothesis gives
$(2k-1)(p_{B'}(X')+p_{B'}(Y'))\le2e(B')$. Multiplying the inequality in Claim~\ref{cl:bipartite-minima} by $2k-1>0$ and using this bound, we obtain
$$
\begin{aligned}
(2k-1)(p_B(X)+p_B(Y))
&\le(2k-1)(p_{B'}(X')+p_{B'}(Y'))+(2k-1)|Z|\\
&\le2e(B')+(2k-1)|Z|.
\end{aligned}
$$
By~\eqref{eq:deleted-edges}, the last term satisfies $(2k-1)|Z|\le2(e(B)-e(B'))$. Substituting this bound, we obtain $(2k-1)(p_B(X)+p_B(Y))\le2e(B')+2(e(B)-e(B'))=2e(B)$.
\setcounter{claim}{\savedclaimnumber}
This completes the proof.
\end{proof}

We now represent the degree sum over $A\subseteq V(H)$ as the number of edges in a bipartite graph. Estimating the two minima in Lemma~\ref{lem2.4} in terms of $\xi_k(H)$ gives the following bound.

\begin{lem}\label{lem2.5}
Let $k\ge2$ be an integer and let $H$ be a graph. Then for every $A\subseteq V(H)$, we have
$\sum_{v\in A}d_H(v)\ge(2k-1)\bigl(|A|-\xi_k(H)\bigr).$
\end{lem}
\begin{proof}
Fix $A\subseteq V(H)$. Let $X=\{u_X:u\in A\}$ and $Y=\{v_Y:v\in V(H)\}$ be disjoint copies of $A$ and $V(H)$, respectively. Construct a bipartite graph $B$ with parts $X$ and $Y$ by joining $u_X$ to $v_Y$ if and only if $uv\in E(H)$. In particular, each edge $uv$ of $H[A]$ gives two distinct edges $u_Xv_Y$ and $v_Xu_Y$ of $B$. For each $u\in A$, the neighbors of $u_X$ are precisely the copies in $Y$ of the neighbors of $u$ in $H$. Thus, $d_B(u_X)=d_H(u)$. Counting each edge of $B$ at its end in $X$, we obtain $e(B)=\sum_{u\in A}d_B(u_X)=\sum_{u\in A}d_H(u)$.

\edef\savedclaimnumber{\number\value{claim}}
\setcounter{claim}{0}
\def\theHclaim{lem.\thelem.\arabic{claim}}
\begin{claim}\label{cl:degree-sum-minima}
$p_B(X)\ge |A|-\xi_k(H)$ and $p_B(Y)\ge |A|-\xi_k(H)$.
\end{claim}
\begin{proof}
By the definition of $\xi_k(H)$, we have $|S|-|\Lambda_H^k(S)|\le\xi_k(H)$ for every $S\subseteq V(H)$. Every subset of $X$ is of the form $S_X=\{u_X:u\in S\}$ for some $S\subseteq A$. By the construction of $B$, we have $d_{S_X}(v_Y)=d_S(v)$ for every $v\in V(H)$. Since $X$ is independent, $\Lambda_B^k(S_X)=\{v_Y:v\in\Lambda_H^k(S)\}$. Thus, $|X\setminus S_X|+|\Lambda_B^k(S_X)|=|A|-\bigl(|S|-|\Lambda_H^k(S)|\bigr)\ge |A|-\xi_k(H)$.
Taking the minimum over all $S\subseteq A$ gives $p_B(X)\ge |A|-\xi_k(H)$.

Every subset of $Y$ is of the form $T_Y=\{v_Y:v\in T\}$ for some $T\subseteq V(H)$. For each $u\in A$, we have $d_{T_Y}(u_X)=d_T(u)$. Since $Y$ is independent and only vertices of $A$ have copies in $X$, $\Lambda_B^k(T_Y)=\{u_X:u\in A\cap\Lambda_H^k(T)\}$. At most $|V(H)\setminus A|$ vertices of $\Lambda_H^k(T)$ lie outside $A$. Thus,
$$
\begin{aligned}
|Y\setminus T_Y|+|\Lambda_B^k(T_Y)|
&=|V(H)|-|T|+|A\cap\Lambda_H^k(T)|\\
&\ge |V(H)|-|T|+|\Lambda_H^k(T)|-|V(H)\setminus A|\\
&=|A|-\bigl(|T|-|\Lambda_H^k(T)|\bigr)\ge |A|-\xi_k(H).
\end{aligned}
$$
Taking the minimum over all $T\subseteq V(H)$ gives $p_B(Y)\ge |A|-\xi_k(H)$.
\end{proof}

By Claim~\ref{cl:degree-sum-minima}, $p_B(X)+p_B(Y)\ge2(|A|-\xi_k(H))$. Since $B$ is bipartite and $k\ge2$, Lemma~\ref{lem2.4} gives $2e(B)\ge(2k-1)(p_B(X)+p_B(Y))\ge2(2k-1)(|A|-\xi_k(H))$.
\setcounter{claim}{\savedclaimnumber}
Dividing by $2$, we obtain $\sum_{v\in A}d_H(v)=e(B)\ge(2k-1)(|A|-\xi_k(H))$.
\end{proof}

In Section~\ref{sec:sharpness}, we use the auxiliary graph $H$ constructed below to show that the upper bound $2k-2$ on $t$ in Theorem~\ref{thm:classification} is best possible. Fix an integer $k\ge2$, and let $m=k-1$ and $D=2m+1=2k-1$. For $a\in\{1,2\}$, let $B_a$ be the bipartite graph with parts $P_a=\{x_{a,1},\ldots,x_{a,2m}\}$ and $Q_a=\{y_{a,1},\ldots,y_{a,2m}\}$ in which $x_{a,u}y_{a,v}$ is an edge if and only if $1\le v\le u\le2m$. Take $B_1$ and $B_2$ vertex-disjoint and let $z$ be a new vertex. Let $L=P_1\cup P_2$ and $R=Q_1\cup Q_2\cup\{z\}$.
Form $H$ from the disjoint union $B_1\cup B_2$ by adding $z$ and joining every pair of distinct vertices of $R$. Then $L$ is an independent set of order $4m$, $R$ is a clique of order $4m+1$, and $z$ has no neighbor in $L$. In each $B_a$, we have $d_{B_a}(x_{a,u})=u$ and $d_{B_a}(y_{a,v})=2m-v+1$. Consequently, $e(B_a)=\sum_{u=1}^{2m}u=mD$ and $e_H(L,R)=2mD$.

\begin{lem}\label{lem2.6}
For the graph $H$ constructed above from $B_1$, $B_2$ and $z$, the following hold.\\
(i) For every integer $h$ with $2\le h\le k$, $\xi_h(H)=|L|-|\Lambda_H^h(L)|=2(h-1)$.\\
(ii) $\xi_1(H)=1$.
\end{lem}
\begin{proof}
\edef\savedclaimnumber{\number\value{claim}}
\setcounter{claim}{0}
\def\theHclaim{lem.\thelem.\arabic{claim}}
\textup{(i)} Fix $2\le h\le k$. We first give a neighborhood bound for $B_1$ and $B_2$.
Let $a\in\{1,2\}$ and let $S$ be a subset of either part of $B_a$. Then
\begin{equation}\label{eq:half-neighborhood}
|\Lambda_{B_a}^p(S)|\ge\max\{0,|S|-p+1\}\qquad (p=1,\ldots,2m).
\end{equation}
Indeed, let $s=|S|$. If $s<p$, then $\Lambda_{B_a}^p(S)=\emptyset$ and both sides of~\eqref{eq:half-neighborhood} are zero. Suppose that $s\ge p$. The degrees in the opposite part of $B_a$ are $1,\ldots,2m$, each occurring once. Hence exactly $2m-(2m-s+p)+1=s-p+1$ vertices in that part have degree at least $2m-s+p$. Each has at most $2m-s$ neighbors outside $S$ and hence at least $p$ in $S$. Since $h\le k=m+1\le2m$, we may apply~\eqref{eq:half-neighborhood} for every $1\le p\le h$.

\begin{claim}\label{cl:auxiliary-expansion}
For every $X\subseteq V(H)$, we have $|\Lambda_H^h(X)|\ge|X|-2(h-1)$.
\end{claim}
\begin{proof}
Fix $X\subseteq V(H)$. Let $s_a=|X\cap P_a|$ for $a\in\{1,2\}$ and let $j=|X\cap R|$. Then $|X|=s_1+s_2+j$. We distinguish four cases according to $j$.

\resetcases
\begin{case}{$j=0$.}\label{case:clique-zero}

By~\eqref{eq:half-neighborhood} with $S=X\cap P_a$ and $p=h$, we have $|\Lambda_H^h(X)\cap Q_a|\ge s_a-h+1$ for $a=1,2$. Since $Q_1\cap Q_2=\emptyset$, we obtain $|\Lambda_H^h(X)|\ge s_1+s_2-2(h-1)=|X|-2(h-1)$.
\end{case}

\begin{case}{$j=1$.}\label{case:clique-one}

Let $X\cap R=\{w\}$. Since $Q_1\cap Q_2=\emptyset$, we may choose $a\in\{1,2\}$ with $w\notin Q_a$. If $w=z$, either choice is possible. Let $a'=3-a$. By~\eqref{eq:half-neighborhood} with $p=h-1$, at least $s_a-h+2$ vertices of $Q_a$ have at least $h-1$ neighbors in $X\cap P_a$.
Each is also adjacent to $w$ since $R$ is a clique. By~\eqref{eq:half-neighborhood} with $p=h$, at least $s_{a'}-h+1$ vertices of $Q_{a'}$ have at least $h$ neighbors in $X\cap P_{a'}$. Thus, $|\Lambda_H^h(X)|\ge(s_a-h+2)+(s_{a'}-h+1)=|X|-2(h-1)$.
\end{case}

\begin{case}{$2\le j\le h$.}\label{case:clique-middle}

Since $R$ is a clique, every vertex of $Q_a$ has at least $j-1$ neighbors in $X\cap R$. Thus, any vertex of $Q_a$ with at least $h-j+1$ neighbors in $X\cap P_a$ belongs to $\Lambda_H^h(X)$. By~\eqref{eq:half-neighborhood} with $S=X\cap P_a$ and $p=h-j+1\in\{1,\ldots,h-1\}$, we have
$|\Lambda_H^h(X)\cap Q_a|\ge s_a-(h-j+1)+1=s_a-h+j$. Summing over $a=1,2$ and using $j\ge2$, we obtain $|\Lambda_H^h(X)|\ge s_1+s_2-2h+2j=|X|-2(h-1)+(j-2)\ge |X|-2(h-1)$.
\end{case}

\begin{case}{$j\ge h+1$.}\label{case:clique-high}

Each vertex of $R$ has at least $j-1\ge h$ neighbors in $X\cap R$, so $R\subseteq\Lambda_H^h(X)$. By~\eqref{eq:half-neighborhood} with $S=X\cap Q_a$ and $p=h$, we have $|\Lambda_H^h(X)\cap P_a|\ge |X\cap Q_a|-(h-1)$ for $a=1,2$. Since $Q_1\cup Q_2=R\setminus\{z\}$, we have $|X\cap Q_1|+|X\cap Q_2|\ge j-1$. Counting separately in $R$, $P_1$ and $P_2$, we obtain $|\Lambda_H^h(X)|\ge |R|+j-1-2(h-1)=4m+j-2(h-1)\ge |X|-2(h-1)$, where the last inequality follows from $s_1+s_2\le |L|=4m$.
\end{case}

Cases~\ref{case:clique-zero}-\ref{case:clique-high} complete the proof of the claim.
\end{proof}

By Claim~\ref{cl:auxiliary-expansion}, $|X|-|\Lambda_H^h(X)|\le2(h-1)$ for every $X\subseteq V(H)$. Hence $\xi_h(H)\le2(h-1)$. For the reverse inequality, take $X=L$. Since $L$ is independent and $z$ has no neighbor in $L$, we have $\Lambda_H^h(L)\subseteq Q_1\cup Q_2$.
For $a=1,2$ and $1\le v\le2m$, the neighbors of $y_{a,v}$ in $L$ are precisely $x_{a,v},\ldots,x_{a,2m}$. Thus, $y_{a,v}\in\Lambda_H^h(L)$ if and only if $2m-v+1\ge h$, or equivalently, $v\le2m-h+1$. Hence $|\Lambda_H^h(L)|=2(2m-h+1)$ and $\xi_h(H)\ge |L|-|\Lambda_H^h(L)|=4m-2(2m-h+1)=2(h-1)$. This proves \textup{(i)}.

\vspace{1mm}
\textup{(ii)} The edges $x_{a,u}y_{a,u}$, where $a\in\{1,2\}$ and $1\le u\le2m$, form a matching covering $V(H)\setminus\{z\}$. For any $X\subseteq V(H)$, the matching partners of the vertices of $X\setminus\{z\}$ are distinct. Each has a neighbor in $X$ and hence belongs to $\Lambda_H(X)$, even if it also lies in $X$. Thus, $|\Lambda_H(X)|\ge|X\setminus\{z\}|\ge|X|-1$, so $\xi_1(H)\le1$. For $X=L\cup\{z\}$, the set $X$ is independent and every vertex of $Q_1\cup Q_2$ is adjacent to $z$. Hence $\Lambda_H(X)=Q_1\cup Q_2$ and $|X|-|\Lambda_H(X)|=(4m+1)-4m=1$. Thus, $\xi_1(H)=1$.
\setcounter{claim}{\savedclaimnumber}
\end{proof}

\section{Proof of Theorem~\ref{thm:classification}}\label{sec:proof}

\begin{proof}[\normalfont\bfseries Proof of Theorem~\ref{thm:classification}]
Let $k\ge2$ be an integer and let $G$ be a graph of order $n\ge k$ with $\beta^k(G)\ge1$.
Fix an integer $t$ with $k\le t\le2k-2$ and $nt$ even. Suppose to the contrary that $G$ has no $t$-factor. By Lemma~\ref{lem2.1}, there is a barrier for a $t$-factor in $G$. Choose a maxmin barrier $(S,T)$. Let $s^*=|S|$, $t^*=|T|$, $G_0=G-S$ and $a=2k-1$. We shall show that
$\eta_t(S,T)\ge0$.

\begin{claim}\label{cl:initial-deficiency}
$\xi_k(G_0)\le s^*$.
\end{claim}
\begin{proof}
Since $k\le t\le2k-2$ and $nt$ is even, Lemma~\ref{lem2.3} \textup{(ii)} gives $s^*\ge k-1$.
Let $X\subseteq V(G_0)$. If $|X|<k$, then $\Lambda_{G_0}^k(X)=\emptyset$, so $|X|-|\Lambda_{G_0}^k(X)|=|X|\le k-1\le s^*$. Suppose that $|X|\ge k$. If $\Lambda_G^k(X)\ne V(G)$, then $|\Lambda_G^k(X)|\ge|X|$ by $\beta^k(G)\ge1$. Otherwise, $|\Lambda_G^k(X)|=n\ge|X|$.
Deleting $S$ preserves all neighbors in $X$ of each vertex of $G_0$. Hence $\Lambda_{G_0}^k(X)=\Lambda_G^k(X)\setminus S$ and $|\Lambda_{G_0}^k(X)|\ge|X|-s^*$. Taking the maximum of $|X|-|\Lambda_{G_0}^k(X)|$ over all $X\subseteq V(G_0)$ proves the claim.
\end{proof}

For each component $C$ of $G_0-T$, let $e_C=e_G(V(C),T)=\sum_{v\in V(C)}d_T(v)$. We delete whole components of $G_0-T$ in two steps, keeping $T$ fixed. Let $\mathcal R_1$ consist of all components $C$ with $d_T(v)\le k-1$ for every $v\in V(C)$. Let $c_0$ be the number of components with $e_C=0$. All of them belong to $\mathcal R_1$. First, delete the vertices of all components in $\mathcal R_1$. Each remaining component $C$ contains a vertex $v_C$ with $d_T(v_C)\ge k$. If $e_C<a$, then
\begin{equation}\label{eq:other-edges}
\sum_{w\in V(C)\setminus\{v_C\}}d_T(w)=e_C-d_T(v_C)\le a-1-k=k-2.
\end{equation}
Thus, $v_C$ is the only vertex of such a component with at least $k$ neighbors in $T$. If every other vertex has a neighbor in $T$, then~\eqref{eq:other-edges} gives $|V(C)|-1\le k-2$.
Let $\mathcal R_2$ consist of the remaining $t$-odd components $C$ with $e_C<a$ that contain a vertex $w$ with $d_T(w)=0$. In the second step, delete the vertices of all components in $\mathcal R_2$. Let $J$ be the resulting graph.

\begin{claim}\label{cl:deletion}
$\xi_k(J)+c_0\le\xi_k(G_0)$.
\end{claim}
\begin{proof}
Choose $X\subseteq V(J)$ with $|X|-|\Lambda_J^k(X)|=\xi_k(J)$. Let $\mathcal A=\{C\in\mathcal R_2:d_{X\cap T}(v_C)\ge k\}$. Form $X'$ from $X$ by adding one vertex from each $C\in\mathcal R_1$ with $e_C=0$ and one vertex $w_C$ with $d_T(w_C)=0$ from each $C\in\mathcal A$. Such a vertex $w_C$ exists by the second deletion rule. Thus, $|X'|=|X|+c_0+|\mathcal A|$.
In $G_0$, every edge leaving a component of $G_0-T$ ends in $T$. None of the added vertices has a neighbor in $T$, so none has a neighbor in $J$. Hence $\Lambda_{G_0}^k(X')\cap V(J)=\Lambda_J^k(X)$. For $C\in\mathcal R_1$ with $e_C=0$, each vertex of $C$ has at most
one neighbor in $X'$, fewer than $k$. If $C\in\mathcal R_1$ and $e_C>0$, then $X'\cap V(C)=\emptyset$. Each vertex of $C$ therefore has at most $k-1$ neighbors in $X'$, all in $X\cap T$. Thus, no vertex of a component in $\mathcal R_1$ belongs to $\Lambda_{G_0}^k(X')$.

Let $C\in\mathcal R_2$. By~\eqref{eq:other-edges}, each vertex of $C$ other than $v_C$ has at most $k-2$ neighbors in $T$ and at most one in $X'\cap V(C)$. Thus, only $v_C$ can belong to $\Lambda_{G_0}^k(X')$. If $C\in\mathcal A$, then $v_C$ has at least $k$ neighbors in $X\cap T$.
Otherwise, $X'\cap V(C)=\emptyset$ and $d_{X'}(v_C)=d_{X\cap T}(v_C)<k$. Hence $|\Lambda_{G_0}^k(X')|=|\Lambda_J^k(X)|+|\mathcal A|$. By the definition of $\xi_k(G_0)$, we obtain
\begin{equation*}
\xi_k(G_0)\ge |X'|-|\Lambda_{G_0}^k(X')|
=|X|-|\Lambda_J^k(X)|+c_0=\xi_k(J)+c_0.\qedhere
\end{equation*}
\end{proof}

Let $\mathcal R=\mathcal R_1\cup\mathcal R_2$ and $E=\sum_{v\in T}d_J(v)$. For each component $C$ of $G_0-T$, let $\varepsilon_C=1$ if $C$ is $t$-odd and $\varepsilon_C=0$ otherwise. Among the $t$-odd components of $J-T$, let $b$ count those with $e_C\ge a$ and $c$ those with $e_C<a$.
Let $q=b+c$. Since we delete whole components and retain $T$, the value of $t|V(C)|+e_C$ is unchanged for every remaining component $C$. Each deleted component $C$ reduces the degree sum over $T$ by exactly $e_C$. Thus,
\begin{equation}\label{eq:component-counts}
q_t(S,T)=q+\sum_{C\in\mathcal R}\varepsilon_C,\qquad \sum_{v\in T}d_{G_0}(v)=E+\sum_{C\in\mathcal R}e_C.
\end{equation}

When $t=2k-2$, $t|V(C)|$ is even, so $C$ is $t$-odd if and only if $e_C$ is odd. The sum $\sum_{C\in\mathcal R}\varepsilon_C$ counts all such components deleted in either step, including any with $e_C\ge a$ deleted in the first step. Every remaining component has $e_C\ge k$.
Among the remaining components with odd $e_C$, those with $e_C\ge2k-1$ are counted by $b$ and those with $k\le e_C\le2k-3$ by $c$. A component with $e_C=2k-2$ is not $t$-odd. For $k=2$, the latter range is empty, so $c=0$. For each $C\in\mathcal R$, we have $e_C-\varepsilon_C=2\floor{\frac{e_C}{2}}\ge0$.

For any $k\le t\le2k-2$, we have $e_C-\varepsilon_C\ge0$ if $e_C\ge1$. For each of the $c_0$ components with $e_C=0$, we have $e_C-\varepsilon_C\ge-1$. Thus, $\sum_{C\in\mathcal R}(e_C-\varepsilon_C)\ge-c_0$. Let $r=t^*-\xi_k(J)$. By Claims~\ref{cl:initial-deficiency} and~\ref{cl:deletion}, $s^*\ge\xi_k(G_0)\ge\xi_k(J)+c_0$, so $s^*-t^*\ge c_0-r$. Substituting~\eqref{eq:component-counts} into~\eqref{eq:tutte}, we obtain
\begin{equation}\label{pos:eq-barrier}
\begin{aligned}
\eta_t(S,T)
 =t(s^*-t^*)+E-q+\sum_{C\in\mathcal R}(e_C-\varepsilon_C)
&\ge t(c_0-r)+E-q-c_0\\&=E-q-tr+(t-1)c_0.
\end{aligned}
\end{equation}
It remains to show that $E-q\ge tr$. We use the following two bounds.

\begin{claim}\label{cl:degree-bounds}
$E\ge ar+c$ and $E\ge ab+kc$.
\end{claim}
\begin{proof}
We first choose a vertex of degree at most $a-1$ in $J$ from each $t$-odd component $C$ of $J-T$ with $e_C<a$. If $V(C)=\{v_C\}$, then $d_J(v_C)=e_C\le a-1$. Otherwise, let $\ell=e_C-d_T(v_C)$.
By~\eqref{eq:other-edges}, $\ell\le k-2$. Since $C$ was not deleted in the second step, every vertex of $C$ has a neighbor in $T$. Thus, $|V(C)|-1\le\sum_{w\in V(C)\setminus\{v_C\}}d_T(w)=\ell$. For each $w\in V(C)\setminus\{v_C\}$, we have $d_T(w)\le\ell$ and all neighbors of $w$ in $J$ lie in $V(C)\cup T$. Hence $d_J(w)\le |V(C)|-1+d_T(w)\le2\ell\le2k-4<a$.

Let $Y$ consist of one such vertex from each of these $c$ components. Then $Y\cap T=\emptyset$ and $|Y|=c$, with $Y=\emptyset$ if $c=0$. Applying Lemma~\ref{lem2.5} to $T\cup Y$ in $J$, we obtain
$$
E+(a-1)c\ge\sum_{v\in T\cup Y}d_J(v)\ge a\bigl(t^*+c-\xi_k(J)\bigr)=a(r+c).
$$
Hence $E\ge ar+c$. Each edge of $J[T]$ contributes twice to $E$, so $E=2e(J[T])+e_J(T,V(J)\setminus T)$. Each of the $b$ components sends at least $a$ edges to $T$, and each of the $c$ components sends at least $k$ by the first deletion rule. Counting just these edges gives $E\ge ab+kc$.
\end{proof}

Subtracting $q=b+c$ from the two bounds in Claim~\ref{cl:degree-bounds} gives $E-q\ge ar-b$ and $E-q\ge(a-1)b+(k-1)c$. Multiplying these inequalities by $t$ and $a-t$, respectively, and
adding them, we obtain
$$
\begin{aligned}
a(E-q)&\ge t(ar-b)+(a-t)\bigl((a-1)b+(k-1)c\bigr)\\
&=atr+a(a-1-t)b+(a-t)(k-1)c\ge atr,
\end{aligned}
$$
where $(a-t)(a-1)-t=a(a-1-t)\ge0$ and $a-t\ge1$. In particular, when $t=2k-2=a-1$, the terms in $b$ cancel and $a(E-q)\ge atr+(k-1)c$. Thus, $E-q\ge tr$ throughout the stated range.
By~\eqref{pos:eq-barrier}, $\eta_t(S,T)\ge(t-1)c_0\ge0$, contrary to the choice of $(S,T)$. This completes the proof of Theorem~\ref{thm:classification}.
\end{proof}

\section{Graphs implying best bounds}\label{sec:sharpness}

We next show that Theorem~\ref{thm:classification} cannot be extended to $t=2k-1$. Fix an integer $k\ge2$ and let $m=k-1$ and $D=2k-1=2m+1$. Take two disjoint copies $H_1,H_2$ of the graph $H$ in Lemma~\ref{lem2.6}. For $a=1,2$, let $L_a$ and $R_a$ be the copies of the independent set
$L$ and the clique $R$ in $H_a$, respectively. Let $G=K_{4m}\vee(H_1\cup H_2)$ and let $S=V(K_{4m})$. Every vertex of $S$ is adjacent to all other vertices of $G$, and no edge joins $H_1$ to $H_2$.

\begin{lem}\label{lem4.1}
The graph $G$ has even order $20k-18$, satisfies $\beta^k(G)=1$ and has no $(2k-1)$-factor.
\end{lem}
\begin{proof}
\edef\savedclaimnumber{\number\value{claim}}
\setcounter{claim}{0}
\def\theHclaim{lem.\thelem.\arabic{claim}}
Since $|L_a|=4m$ and $|R_a|=4m+1$, we have $|V(G)|=4m+2(8m+1)=20k-18$.

\begin{claim}\label{cl:sharp-expansion}
For every $W\subseteq V(G)$ with $|W|\ge k$, we have $|\Lambda_G^k(W)|\ge|W|$.
\end{claim}
\begin{proof}
Let $i=|W\cap S|$ and $W_a=W\cap V(H_a)$ for $a=1,2$. Then $|W|=i+|W_1|+|W_2|$. Each vertex of $S\setminus W$ is adjacent to every vertex of $W$. Since $|W|\ge k$, we have $S\setminus W\subseteq\Lambda_G^k(W)$.

\resetcases
\begin{case}{$0\le i<k$.}\label{case:counter-small}

Let $h=k-i$. Each vertex $v\in V(H_a)$ is adjacent to all $i$ vertices of $W\cap S$ and has no neighbor in the other copy of $H$. Thus, $d_W(v)=i+|\Lambda_{H_a}(v)\cap W_a|$, so
$\Lambda_G^k(W)\cap V(H_a)=\Lambda_{H_a}^h(W_a)$. Since $H_a\cong H$, we have
$|W_a|-|\Lambda_{H_a}^h(W_a)|\le\xi_h(H_a)=\xi_h(H)$. This inequality also holds when $|W_a|<h$, since the maximum defining $\xi_h(H_a)$ is taken over all subsets of $V(H_a)$. Counting separately in $S\setminus W$, $V(H_1)$ and $V(H_2)$, we obtain
$$
|\Lambda_G^k(W)|-|W|\ge 4m-i+\sum_{a=1}^2\bigl(|W_a|-\xi_h(H)\bigr)-|W|
=4m-2i-2\xi_h(H).
$$
If $0\le i\le k-2$, then $2\le h\le k$. By Lemma~\ref{lem2.6} \textup{(i)},
$\xi_h(H)=2(h-1)$, so $|\Lambda_G^k(W)|-|W|\ge4m-2i-4(k-i-1)=2i\ge0$. If $i=k-1=m$, then $h=1$. By Lemma~\ref{lem2.6} \textup{(ii)}, $\xi_1(H)=1$, so $|\Lambda_G^k(W)|-|W|\ge2m-2\ge0$.
\end{case}

\begin{case}{$i\ge k$.}\label{case:counter-large}

Every vertex outside $S$ is adjacent to all $i$ vertices of $W\cap S$. If $|W|\ge k+1$, each vertex of $W\cap S$ has $|W|-1\ge k$ neighbors in $W$. Thus, $\Lambda_G^k(W)=V(G)$ and $|\Lambda_G^k(W)|\ge|W|$. If $|W|=k$, then $i=k$ and $W\subseteq S$. Every vertex outside $W$
is adjacent to all $k$ vertices of $W$, whereas each vertex of $W$ has only $k-1$ neighbors in $W$. Thus, $\Lambda_G^k(W)=V(G)\setminus W$, and $|\Lambda_G^k(W)|-|W|=|V(G)|-2k=18(k-1)\ge0$.
\end{case}
\end{proof}

Let $T=L_1\cup L_2$. Then $T\cap S=\emptyset$ and $|T|=8m\ge k$. Since $L_1$ and $L_2$ are independent and no edge joins them, $T$ is independent.

\begin{claim}\label{cl:sharp-witness}
$|\Lambda_G^k(T)|=|T|$ and $\Lambda_G^k(T)\ne V(G)$.
\end{claim}
\begin{proof}
Every vertex of $S$ is adjacent to all $8m$ vertices of $T$. For $a=1,2$, all neighbors in $T$ of a vertex of $H_a$ lie in $L_a$. Thus, $\Lambda_G^k(T)$ is the disjoint union of $S$, $\Lambda_{H_1}^k(L_1)$ and $\Lambda_{H_2}^k(L_2)$. By Lemma~\ref{lem2.6} \textup{(i)} with $h=k$,
$|\Lambda_{H_a}^k(L_a)|=|L_a|-2(k-1)=2m$ for $a=1,2$. Hence
$|\Lambda_G^k(T)|=4m+2(2m)=8m=|T|$. Since $T$ is independent, $\Lambda_G^k(T)\cap T=\emptyset$.
Thus, $\Lambda_G^k(T)\ne V(G)$.
\end{proof}

By Claim~\ref{cl:sharp-expansion}, every ratio in the definition of $\beta^k(G)$ is at least $1$. By Claim~\ref{cl:sharp-witness} and $|T|\ge k$, $T$ attains the ratio $1$. Thus, $\beta^k(G)=1$.
We now use the same sets $S$ and $T$ in Tutte's criterion.

\Needspace{4\baselineskip}
\begin{claim}\label{cl:sharp-barrier}
$q_D(S,T)=2$ and $\eta_D(S,T)=-2$.
\end{claim}
\begin{proof}
Deleting $S\cup T$ leaves the two disjoint cliques $G[R_1]$ and $G[R_2]$. For $a=1,2$, all edges from $R_a$ to $T$ end in $L_a$. For each $1\le j\le2m$, exactly two vertices of $L_a$ have $j$ neighbors in $R_a$, namely the copies of $x_{1,j}$ and $x_{2,j}$. Thus,
\begin{equation}\label{eq:clique-edges}
e_G(R_a,T)=2\sum_{j=1}^{2m}j=2mD,\qquad
D|R_a|+e_G(R_a,T)=D(4m+1)+2mD=D(6m+1).
\end{equation}
Both $D$ and $6m+1$ are odd. Thus, each clique is $D$-odd and $q_D(S,T)=2$. Since $T$ is independent, $\sum_{v\in T}d_{G-S}(v)$ counts precisely the edges from $T$ to $R_1\cup R_2$. By~\eqref{eq:clique-edges}, this sum is $2(2mD)=4mD$. With $|S|=4m$ and $|T|=8m$, \eqref{eq:tutte} gives $\eta_D(S,T)=D(4m-8m)+4mD-2=-2$.
\end{proof}

By Claim~\ref{cl:sharp-barrier} and Lemma~\ref{lem2.1}, $G$ has no $(2k-1)$-factor.
\setcounter{claim}{\savedclaimnumber}
\end{proof}

\vspace{5mm}
\noindent
{\bf Declaration of competing interest}
\vspace{3mm}

The authors declare that they have no known competing financial interests or personal relationships that could have appeared to influence the work reported in this paper.

\vspace{5mm}
\noindent
{\bf Data availability}
\vspace{3mm}

No data was used for the research described in this paper.

\vspace{5mm}
\noindent
{\bf AI assistance}
\vspace{3mm}

The authors used AI tools as an assistance in the development of the paper. All arguments in the paper have been independently written and verified by the authors, who take full responsibility for the contents of the paper.

\begingroup
\hypersetup{urlcolor=black}

\endgroup
\end{document}